\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\CP}{\mathcal P}
\newcommand{\COP}{\mathcal C}
\title{Forbidden Minors for Semidefinite Lifts of Sparse Copositive Cones}
\author{requirebuzz}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We characterize when the cone of copositive matrices with a prescribed zero pattern admits a finite real semidefinite lift. The forbidden minors are the five-vertex fan and the graph formed by four triangles with a common edge. The same criterion holds for the dual cone of completely positive completions and for the graph to be SPN. When a lift exists, blocks of size at most five suffice. The key distinction from non-SPN results is that each forbidden minor obstructs all finite semidefinite lifts, not merely an SPN decomposition.
\end{abstract}
Let $G=(V,E)$ be finite and simple. The cone $\COP_G$ consists of real symmetric matrices that vanish at off-diagonal nonedges and satisfy $x^\top A x\ge0$ for all $x\ge0$. Edge positions may also vanish. Let $\CP_G$ consist of specified diagonals and edge entries admitting a completely positive completion. We use the trace pairing, which counts edge entries twice. SPN means a sum of a positive semidefinite matrix and an entrywise nonnegative matrix. A graph is SPN if every copositive matrix with graph exactly $G$ is SPN.
\begin{theorem}\label{thm}
The following are equivalent for $G$:
\begin{enumerate}
\item $\COP_G$ admits a finite real semidefinite lift;
\item $\CP_G$ admits a finite real semidefinite lift;
\item $G$ has neither the fan $F_5$ nor the four-triangle book $T_6$ as a minor;
\item every nontrivial block is a bridge, a $K_4$ with at most one edge subdivided, or the union of two, three or four internally vertex-disjoint paths between the same two vertices;
\item $G$ is SPN.
\end{enumerate}
In the finite case both cones have a lift with blocks of size at most five. The obstructions are minor-minimal.
\end{theorem}
Here $F_5$ is obtained by adding a universal vertex to a four-vertex path. Equivalently it is the graph on $\{1,\dots,5\}$ joining vertices at distance at most two in this order. $T_k$ consists of $k-2$ triangles with a common edge.

\section{Two tools for excluding lifts}
By Bodirsky--Kummer--Thom \cite[Theorem~3.15, Remarks~3.16--3.17]{bkt}, if $\COP_G$ admits a finite lift, some common positive even integer $d$ makes every supported copositive $q$ a sum of squares under $x_i=X_i^d$. Indeed the support is $\{2e_i:i\in V\}\cup\{e_i+e_j:ij\in E\}$, and doubling exponents identifies orthant nonnegativity with global nonnegativity on doubled support. All square roots in such an expression are homogeneous of degree $d$, since their highest and lowest homogeneous squares cannot cancel. In the following formulas lower-case variables are the $d$th powers of their upper-case counterparts.

\begin{lemma}\label{move}
Let a homogeneous degree-$d$ polynomial vector satisfy $Q(X,Y,0)=u(X^d-Y^d)$. If $Q(t,t,Z)$ is bounded as $t\to+\infty$ for every fixed $Z$, then for any fixed real $s$,
\[
 Q((t^d+s)^{1/d},t,Z)\longrightarrow Q(0,0,Z)+s u.
\]
\end{lemma}
\begin{proof}
$Q(t,t,Z)$ is a bounded polynomial in $t$, hence constant. On terms containing a coordinate of $Z$, the total degree in $X,Y$ is at most $d-1$; the displacement in $X$ is $O(t^{1-d})$, so their change is $O(t^{-1})$. The rest changes by exactly $su$.
\end{proof}
\begin{lemma}\label{mono}
Suppose the pairwise nonproportional linear forms $L_i(x,y)=\alpha_i x+\beta_i y$ have $\alpha_i\beta_i\ne0$ and are simultaneously positive at $(1,t)$ on a positive open interval. A homogeneous degree-$d$ polynomial vector satisfying $\|Q(X,Y,A)\|^2=\sum_i(a_i-L_i(x,y))^2$ must equal $\sum_i u_i(a_i-L_i(x,y))$ for orthonormal constant vectors $u_i$.
\end{lemma}
\begin{proof}
Use the coefficients of $A_i^d$ to subtract constant vector multiples of $A_i^d-L_i(X^d,Y^d)$, so that the remainder has every $A_i$ degree less than $d$. Set $X=1$. When $Y^d$ belongs to the specified interval, all positive roots $A_i=L_i(1,Y^d)^{1/d}$ make the remainder vanish. The polynomials $\alpha_i+\beta_iY^d$ have simple disjoint zero sets. A complex based loop winding once around a single zero and no others changes that root by a primitive $d$th root of unity and leaves other roots unchanged. Analytic continuation gives vanishing at all independent choices of roots at every base point in the interval. Multivariate interpolation over this product of $d$-point sets forces each coefficient in the $A_i$ to vanish for an interval of $Y$, hence identically. Homogeneity restores $X$; the leading terms in the $a_i$ give orthonormality.
\end{proof}

\section{The fan and the four-triangle book}
For $F_5$ use the copositive form from \cite[Lemma~7.1]{sm}
\[
 q(z)=\sum_{i=1}^5 z_i^2-2\sum_{i=1}^4 z_i z_{i+1}
                              +2\sum_{i=1}^3 z_i z_{i+2}.
\]
Writing $D=z_1-z_2+z_3-z_4+z_5$ gives
$q=D^2+2(z_1z_4+z_2z_5-z_1z_5)$. The bracket is nonnegative if $z_4\ge z_5$ or $z_2\ge z_1$. Otherwise set $a=z_1-z_2>0$, $b=z_5-z_4>0$; then the bracket is $z_2z_4-ab$ while $D=a+b+z_3$, proving nonnegativity. If the power-substituted form were $\|Q\|^2$, on each consecutive triple its square is $(z_i-z_{i+1}+z_{i+2})^2$, so Lemma~\ref{mono} forces a fixed vector times this expression on the triple. The overlapping triples make the pure coefficient vectors alternate $v,-v,v,-v,v$, with $\|v\|=1$. Restrict $Z_3=Z_4=0$; the squared norm is $(z_1-z_2)^2+z_5^2$. Taking $Z_5=1$ and applying Lemma~\ref{move} with $s=1$ yields $2v$ as limit, contradicting the squared norm $2$. This single form excludes every even $d$.

For $T_6$ let $x,y$ be the central variables and $a_i$ the leaves, $1\le i\le4$. For distinct positive knots $k_1<\cdots<k_4$ set
\[
 c_i=\prod_{j\ne i}|k_i-k_j|^{-1},\qquad
 p_i=\sqrt{c_i/(c_1+c_3)},\qquad L_i=(-1)^{i+1}p_i(k_i x-y).
\]
The degree-three coefficient in Lagrange interpolation of $1,t,t^2$ gives $P:=L_1^2+L_3^2=L_2^2+L_4^2$. The form $P+\sum_i(a_i^2-2a_iL_i)$ is supported on $T_6$. Minimizing the leaves over nonnegative values gives, for $x>0$, the residual
\[
 \frac{x^2}{c_1+c_3}\sum_{i=1}^4(-1)^{i+1}c_i(y/x-k_i)_+^2.
\]
The sum is zero outside $[k_1,k_4]$ by the three interpolation identities. It is $c_1(t-k_1)^2$ on the first knot interval and $c_4(t-k_4)^2$ on the last. On the middle interval it is $c_1(t-k_1)^2-c_2(t-k_2)^2$, nonnegative because the ratio $(t-k_2)/(t-k_1)$ increases and the value at the last point is positive. Continuity covers $x=0$.

Suppose some common even $d$ works for this family. Choose
\[
 k_1=1,\quad k_2=1+\epsilon^2,\quad
 k_3=1+2\epsilon^2,\quad k_4=1+2\epsilon^2+\epsilon,
\]
and denote a square-root vector by $Q_\epsilon$. On $A_2=A_4=0$ the squared norm is $(a_1-L_1)^2+(a_3-L_3)^2$; on $A_1=A_3=0$ it is $(a_2-L_2)^2+(a_4-L_4)^2$. Lemma~\ref{mono} applies for $0<y/x<k_1$ and $y/x>k_4$, respectively. Let the corresponding orthonormal pairs be $(u_1,u_3)$ and $(u_2,u_4)$. Setting the leaves to zero equates $u_1 L_1+u_3 L_3$ to $u_2 L_2+u_4 L_4$. Since each pair of forms is independent, the two planes coincide before taking the limit.

Embed each $Q_\epsilon$ into the same Euclidean dimension, the number of degree-$d$ monomials, by isometry on its coefficient span. Its norm is uniformly bounded on the unit sphere, so its coefficients have a converging subsequence. The plane condition passes to the limit by using the projection $u_1u_1^\top+u_3u_3^\top$. The limit of $\epsilon^5(c_i)$ is $(1/2,1,1/2,0)$; thus the limits of $p_i$ are $(1/\sqrt2,1,1/\sqrt2,0)$. In the limit set $v=(u_1+u_3)/\sqrt2=-u_2$ and $w=(u_1-u_3)/\sqrt2$; then $u_4=\pm w$.

Now set $A_2=0$, and let $H(A_1,A_3,A_4)$ denote the limiting vector with $X=Y=0$. With $z=x-y$, its full squared norm on $A_2=0$ is
\[
 z^2-\sqrt2\,z(a_1+a_3)+a_1^2+a_3^2+a_4^2.
\]
With no leaves the vector is $-vz$, so Lemma~\ref{move} makes the same expression the squared norm of $H-vz$ for each real $z$. Coefficient comparison gives $\langle v,H\rangle=(a_1+a_3)/\sqrt2$. Subtracting this component yields a vector $R$ with squared norm $(a_1-a_3)^2/2+a_4^2$, whose restriction to $A_4=0$ is $w(a_1-a_3)/\sqrt2$ and to $A_1=A_3=0$ is $\pm wa_4$. Apply Lemma~\ref{move} again with $s=\sqrt2$ and $A_4=1$. The limit $w\pm w$ has squared norm $0$ or $4$, whereas the formula gives $2$. This contradiction excludes a common $d$. The argument does not claim one fixed positive $\epsilon$ excludes every $d$.

\section{Minors and the SPN direction}
The completely positive cone is closed, by compactness of its trace-one base of nonnegative unit-vector outer products and their convex combinations. The partial Gram projection retains all diagonals, so completions of a convergent sequence of partial Gram matrices are bounded by Cauchy--Schwarz; the image cone is closed. Testing nonnegative vector outer products shows that $\CP_G$ and $\COP_G$ are dual. A closed cone admits a finite lift exactly when its dual does \cite[Remark~3.17]{bkt}.

Deleting edges or vertices is projection of $\CP_G$. Contracting an edge $ij$ is projecting its exposed face cut out by $X_{ii}+X_{jj}-2X_{ij}=0$: in a nonnegative Gram representation this equation equates its two vectors, and conversely duplicating the vector at the contracted vertex lifts back. Thus liftability is inherited by minors. The two obstruction proofs show that liftability implies exclusion of $F_5,T_6$.

Hogben--Shaked-Monderer \cite[Theorem~5.1]{hsm} classify the blocks without $F_5$ as bridges, single-edge subdivisions of $K_4$ (including no subdivision), and subdivisions of the graphs $T_k$. If the latter consists of five or more paths, contract one path to length one and four others to length two, retaining an original length-one path if present, to obtain $T_6$. The blocks in Theorem~\ref{thm} without a four-path block are SPN by \cite{sm,corr,survey}. The next section supplies the remaining case. At a cut vertex, split the copositive form as $a x^2+\sum_i q_i(x,z_i)$ with $q_i$ having no $x^2$ term. Set $c_i=-\inf_{z_i\ge0}q_i(1,z_i)$. These constants are nonnegative and finite, with $\sum_i c_i\le a$, by copositivity and independence of variables. Each $c_i x^2+q_i$ is copositive by homogeneity and continuity, so the block decompositions glue. Finally, for an SPN graph the lift is
\[
 \COP_G=\{A:\ A\text{ vanishes on off-diagonal nonedges},
                 \ \exists B\succeq0,\ A-B\ge0\text{ entrywise}\}.
\]
Zero entries at allowed edges follow by adding an arbitrarily small positive edge entry and taking a limit; the PSD decompositions are bounded by their diagonals.

In particular $F_5,T_6$ are the two minimal obstructions. For $F_5$, its proper minors lie on at most five vertices and do not contain the fan; \cite[Theorem~7.3]{sm} and \cite{corr} give the SPN assertion there. For $T_6$, deleting the common edge gives $K_{2,4}$, contracting it gives a star, and deleting or contracting other edges gives $T_5$ with or without a leaf. The corrigendum \cite{corr} covers $T_5$ and $K_{2,4}$. Vertex deletions follow by subgraphs. On chordal graphs the allowed blocks are precisely $K_2,K_3,K_4,T_4,T_5$; a nontrivial subdivision of the $K_4$ edge creates a chordless cycle, and in the path blocks chordality requires a length-one path and all others of length two. If each block has at most one vertex of degree at least four within the block, the $F_5$ obstruction alone suffices. The trace-one slices of the two obstruction completion cones give compact examples in affine dimensions eleven and fourteen, respectively, by boundedness of partial Gram entries and the standard homogenization of a bounded base. These dimensions are not claimed minimal.

\section{A decomposition for four parallel paths}
The assertion that every finite $T_5$ subdivision is SPN has a prior public claim \cite{omega}; the following independent proof is included for the classification. Choose a counterexample among four-path graphs and subgraphs with fewest vertices, then fewest nonzero edges. All paths are present (else the known three-path result applies), all diagonals are positive, and negative edges connect all vertices. Indeed a zero diagonal has no negative neighbor; and distinct negative components can be split off and glued by an entrywise nonnegative remainder. If an internal vertex has two negative incident edges, minimizing its variable completes a square and shortens that path. The Schur complement is copositive, and lies on a smaller four-path graph or at most three paths if edges merge. The removed square is positive semidefinite, a contradiction. Thus the all-negative path required by negative connectivity must be a single edge. Each of the other three paths has precisely one positive edge, and at most one negative edge on each side. Normalize internal diagonals to one. The three possible forms with central variables $x,y$ are
\[
 L:\ell^2-2(Px-Hy)\ell,\quad
 R:m^2-2(Qy-Kx)m,\quad
 S:a^2+b^2+2rab-2pxa-2qyb,
\]
with all displayed scalar coefficients positive. At least one path must have type $S$ by the known $T_5$ result.

Fix all coefficients except the $r$ on the $S$ paths. For $r\ge1$, minimizing at fixed $a+b$ shows it can be reduced to $1$ without changing the minimum on the nonnegative orthant. Minimize the sum of the $r$'s over the compact set of reduced choices preserving copositivity. None can vanish by edge minimality. At $x=1,y=t\ge0$, write $F(t)$ for the full minimum over the internal coordinates. The $L,R$ contributions are $-(P-Ht)_+^2$ and $-(Qt-K)_+^2$. For $S$, if $0<r<1$, set $\zeta=1-r^2$, $\lambda=rp/q$, $\mu=p/(rq)$; the contribution is
\[
 f(t)=
 \begin{cases}
 -p^2&t\le\lambda,\\
 -(p^2+q^2t^2-2rpqt)/\zeta&\lambda\le t\le\mu,\\
 -q^2t^2&t\ge\mu.
 \end{cases}
\]
This follows by taking the unconstrained critical point when both coordinates are nonnegative, and otherwise minimizing on an axis. The branches meet to first order. At $r=1$ the value is $-\max(p^2,q^2t^2)$ with collapsed interval $\lambda=\mu=p/q$.

For each $S$ there is a zero $t_0$ of $F$ on its closed activity interval $[\lambda,\mu]$. Otherwise reduce the corresponding $r$ slightly: the change is supported in a fixed compact neighborhood of this interval, where $F$ has a positive margin, and is uniformly small there. Uniformity, including at $r=1$, follows because the minimizers on a bounded $t$-interval lie in a common bounded box, by the lower bound $a^2+b^2$ for the internal quadratic part. The value for $x=0$ is unchanged as well. If $r=1$, the left-to-right derivative jump at this contact is strictly downward; all other derivative jumps are downward too. This is impossible at an interior zero of a nonnegative function. Hence every $r<1$ and $F$ is continuously differentiable.

Remove the sign constraint on $a$ of one $S$ path and eliminate it by a Schur complement. The result cannot be copositive, or minimality and adding back the square would contradict the counterexample. The replacement contribution is
\[
 \widetilde f(t)=-p^2-(qt-rp)_+^2/\zeta,
\]
agreeing up to $\mu$ and quadratic thereafter. Thus $\widetilde F$ becomes negative somewhere to the right of $\mu$. Its value and first derivative vanish at $t_0$. If $t_0<\mu$ its right second derivative is nonnegative there; if $t_0=\mu$ its left second derivative is nonnegative there and the replacement has no curvature change at $\mu$. It follows that another path must cause a downward jump of the second derivative at or after $t_0$, strictly after if $t_0<\mu$. The only such jumps to the right are from an $R$ knot $K/Q$ or another $S$ left endpoint $\lambda'$. Reversing left and right by eliminating $b$ gives an $L$ knot $P/H$ or an $S$ right endpoint at or before $t_0$, strictly before if $t_0>\lambda$.

Choose the largest contact among the $S$ paths, preferring ones strictly below their right endpoint in a tie. Another path's $S$ left endpoint could qualify only at equality, with the other contact at that left endpoint and therefore strictly below its own right endpoint, contrary to this choice. So there is an $R$. The symmetric argument gives an $L$. Thus there is exactly one of each, with $P/H\le t_0\le K/Q$. Scale $y$ to make $t_0=1$, so $P\le H$, $Q\le K$, $rp\le q$, and $rq\le p$.

Let $C(x,y)$ denote the central form. Subtracting the unconstrained minimum contribution in absolute value leaves
\[
 C(x,y)-(p^2x^2+q^2y^2-2rpqxy)/\zeta=\kappa(x-y)^2.
\]
Indeed the form vanishes to first order at $(1,1)$, because the two short-path contributions vanish there to first order and the $S$ formula agrees to first order at its boundaries. On the nontrivial activity interval, minimizing $S$ while setting the short variables zero implies $\kappa\ge0$. Copositivity with the $R$ variable fixed at zero for $0\le t\le1$ implies
\[
 P-Ht\le\sqrt{\kappa(1-t)^2+(rp-qt)_+^2/\zeta}.
\]
Write the right side as the maximum of $\alpha\sqrt\kappa(1-t)+\beta(rp-qt)/\sqrt\zeta$ over the nonnegative unit disk in $(\alpha,\beta)$. The elementary affine minimax theorem on the disk and $[0,1]$ gives a single pair that dominates $P-Ht$ throughout. Rescale the pair down to have equality at zero: if its former intercept is $U\ge P$ and slope is $-V$, the $t=1$ inequality gives $V\le U+H-P$, and rescaling gives slope magnitude at most $H$. Thus
\[
 \alpha\sqrt\kappa+\beta rp/\sqrt\zeta=P,\qquad
 \alpha\sqrt\kappa+\beta q/\sqrt\zeta\le H.
\]
Similarly choose a pair $(\gamma,\delta)$ in the nonnegative unit disk with $\gamma\sqrt\kappa+\delta rq/\sqrt\zeta=Q$, $\gamma\sqrt\kappa+\delta p/\sqrt\zeta\le K$.

Take unit $e,f$ of inner product $r$ and unit $e_0$ orthogonal to both. Let
\[
 W=\sqrt\kappa(x-y)e_0+
  \left(a-\frac{px-rqy}{\zeta}\right)e+
  \left(b-\frac{qy-rpx}{\zeta}\right)f.
\]
Its square is the central form plus the $S$ term. Set $e_1=(f-re)/\sqrt\zeta$, $e_2=(e-rf)/\sqrt\zeta$,
$u=-\alpha e_0-\beta e_1$ and $v=\gamma e_0-\delta e_2$. In $\|W+\ell u+mv\|^2$ the new diagonal coefficients are at most one, the coefficients of $\ell x,my$ are exactly $-2P,-2Q$, and those of $\ell y,mx$ are at most $2H,2K$. The new internal cross terms are nonpositive: $e_1$ is orthogonal to $e$ and has inner product $\sqrt\zeta$ with $f$, and $e_2$ has the symmetric property, while $\langle u,v\rangle=-\alpha\gamma-r\beta\delta\le0$. Therefore the coefficientwise remainder is nonnegative, giving SPN, the required contradiction.

\section{A uniform bound on block size}
We show the existence of a decomposition into an entrywise nonnegative matrix and PSD matrices supported on at most five vertices. Use again a smallest counterexample, in vertices and nonzero edges. The reductions in the previous section preserve the asserted form: removing a zero-diagonal row, splitting negative components, and eliminating a degree-two vertex with two negative edges (the square added back uses at most three vertices). The cut-vertex splitting in Section~3 also preserves it. For a subdivided $K_4$ edge, negative-edge connectivity permits at most one positive edge along the path, and the absence of consecutive negative edges on it leaves at most two internal vertices. For a parallel-path block negative-edge connectivity again gives one negative direct edge and the other paths of type $L,R,S$. At most three paths give at most six vertices. Four paths and at least seven vertices require two paths of type $S$. But the contact proof above still applies: reducing an edge entry and adding an entrywise nonnegative difference, or giving a copositive Schur complement and adding a three-supported square, would contradict minimality for this stronger decomposition. The same argument therefore forces both $L$ and $R$, ruling out two $S$ paths.

For at most five vertices the SPN decomposition itself suffices. A remaining six-vertex block has at most eight edges, so negative connectivity leaves at most three positive edges. Delete one endpoint of each positive edge to choose a set $I$ of three vertices with no positive edge. By SPN write $A=B+N$, $B\succeq0$ and $N\ge0$ entrywise. The principal matrix $B[I,I]$ has nonpositive off-diagonal entries and is a sum of outer products of vectors supported on at most two vertices. Indeed, for a positive definite such matrix $D$, $D^{-1}\ge0$ entrywise by the Neumann series for $D=sI-(sI-D)$ with $s$ large. Congruence by the diagonal of $D^{-1}\mathbf1>0$ makes its row sums positive; a matrix with these signs and row sums is a nonnegative diagonal plus a nonnegative sum of edge Laplacians. Undo the congruence, and pass to the limit for singular matrices, using the bound of each term's trace by the total trace and collecting terms on each support. Map the three original Gram vectors isometrically to those provided by this factorization, and extend the isometry to the remaining vectors by adding orthogonal coordinates if needed. Each coordinate is supported on at most two vertices of $I$ and at most three others. This represents $B$ as required.

These supported PSD blocks and scalar nonnegativity constraints give the claimed lift; dualizing a closed pointed cone preserves maximal block size, by first restricting each feasible block to its minimal face and applying strict-feasibility duality (or \cite{av}). The upper bound five is not claimed optimal: $K_4$ needs four, since its completely positive completion cone is the full $\mathrm{CP}_4$ \cite[Corollary~16]{av}.

\noindent AI assistance was used.
\end{document}